\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Largest null subspaces of the trace three-form on classical Lie algebras in characteristic 2: the Borel dimension or one more},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\Kb}{\overline{K}}
\newcommand{\Ftwo}{\mathbb{F}_2}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Alt}{\mathrm{Alt}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\slie}{\mathfrak{sl}}
\newcommand{\splie}{\mathfrak{sp}}
\newcommand{\solie}{\mathfrak{so}}
\newcommand{\altlie}{\mathfrak{alt}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Cut}{\mathrm{Cut}}
\newcommand{\T}{\mathsf{T}}

\title{Largest null subspaces of the trace three-form on classical Lie algebras in characteristic 2: the Borel dimension or one more}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Hivert proved that for a complex semisimple Lie algebra with Killing form $\kappa$, the largest subspaces on which $\kappa([x,y],z)$ vanishes have the dimension of a Borel subalgebra. Over every field of characteristic $2$ we determine this dimension for $\tr([X,Y]Z)$ on $\slie_n$ and for $\tr(XYZ)$ on $\splie_{2m}$, the split orthogonal $\solie_{2m}$ and the symmetric $n\times n$ matrices with zero diagonal, a reduction of $\solie_n$. It is the Borel dimension of the complex algebra for $\splie_{2m}$, for $\slie_n$ with $n$ odd and for symmetric matrices with $n$ odd or $n=4$, and one more for $\slie_n$ with $n$ even, $\solie_{2m}$ with $m\ge2$ and symmetric matrices with $n\ge6$ even. Borel's fixed-point theorem reduces the upper bounds to counting root sets with no three summing to zero. This bounds, and for every $n$ except the multiples of $4$ from $8$ on determines, the largest dimension of an affine space of graphs on $n$ vertices with constant triangle parity.
\end{abstract}

\section{Introduction}

Let $\tau$ be a trilinear form on a vector space $L$. A subspace $V\subseteq L$ is \emph{null} if $\tau(x,y,z)=0$ for all $x,y,z\in V$, and $\nu(L,\tau)$ denotes the largest dimension of a null subspace. Hivert \cite[Definition~1.2 and Corollary~2.3]{Hi11} proved that for a complex semisimple Lie algebra $\mathfrak g$ with Killing form $\kappa$ and $w(x,y,z)=\kappa([x,y],z)$,
\[
\nu(\mathfrak g,w)=\tfrac12(\dim\mathfrak g+\operatorname{rank}\mathfrak g),
\]
the dimension of a Borel subalgebra (a Borel subalgebra is null); he used the null subspaces of this dimension to describe some wonderful compactifications by linear equations. This note computes $\nu$ over fields of characteristic $2$ for four families of matrix algebras. What changes in characteristic $2$ is that the roots $e_i+e_j$ and $e_i-e_j$ of the orthogonal and symplectic algebras impose the same linear condition, so a null subspace can be one dimension larger than a Borel subalgebra. Over $\Ftwo$ one of the four forms is the trilinear form obtained by polarizing the parity of the number of triangles of a graph (Section~\ref{sec:tri}), so the theorem bounds the affine spaces of graphs on which triangle parity is constant, and with them the depth of parity decision trees for it (Theorem~\ref{thm:tri}).

Throughout, $K$ is a field of characteristic $2$, $\Kb$ is its algebraic closure, and $[P]\in\{0,1\}$ is $1$ exactly when the statement $P$ holds. $\Sym_N(K)$ is the space of symmetric $N\times N$ matrices and $\Alt_N(K)$ its subspace of matrices with zero diagonal. Let $J$ be the $2m\times2m$ matrix with blocks $\left(\begin{smallmatrix}0&I\\ I&0\end{smallmatrix}\right)$ and $\omega(u,v)=u^{\T}Jv$. We consider
\begin{gather*}
\slie_n(K)=\{X\in K^{n\times n}:\tr X=0\},\qquad \altlie_n(K)=\Alt_n(K),\\
\splie_{2m}(K)=\{SJ:S\in\Sym_{2m}(K)\},\qquad \solie_{2m}(K)=\{AJ:A\in\Alt_{2m}(K)\},
\end{gather*}
the first with the form $w(X,Y,Z)=\tr([X,Y]Z)$ and the other three with $t(X,Y,Z)=\tr(XYZ)$, where $[X,Y]=XY+YX$. Here $\splie_{2m}(K)=\{X:\omega(Xu,v)=\omega(u,Xv)\text{ for all }u,v\}$ is the Lie algebra of the symplectic group of $\omega$, and $\solie_{2m}(K)=\{X:\omega(Xv,v)=0\text{ for all }v\}$ is the Lie algebra of the orthogonal group of the quadratic form $\sum_{i\le m}v_iv_{m+i}$, whose polar form is $\omega$. These descriptions agree with the definitions above: $\omega(Xu,v)=\omega(u,Xv)$ for all $u,v$ means $X^{\T}J=JX$, which holds for $X=SJ$ because then both sides equal $JSJ$; and $\omega(Xv,v)=v^{\T}(X^{\T}J)v$ vanishes for every $v$ exactly when $X^{\T}J$ is symmetric with zero diagonal, which for $X=AJ$ holds because $X^{\T}J=JAJ\in\Alt_{2m}(K)$, and conversely gives $X=(JMJ)J$ with $M=X^{\T}J\in\Alt_{2m}(K)$. Finally $\altlie_n(K)$ is closed under the bracket: for symmetric $X,Y$ the matrix $XY+YX$ is symmetric with diagonal entries $2(XY)_{ii}=0$.

\begin{theorem}\label{thm:main}
Let $K$ be a field of characteristic $2$.
\begin{enumerate}[(a)]
\item For every $n\ge2$: $\nu(\slie_n(K),w)=\binom n2+n-1+[n\text{ even}]$.
\item For every $m\ge1$: $\nu(\splie_{2m}(K),t)=m^2+m$.
\item For every $m\ge1$: $\nu(\solie_{2m}(K),t)=m^2+[m\ge2]$.
\item For every $n\ge1$: $\nu(\altlie_n(K),t)=\lfloor n^2/4\rfloor+[n\text{ even and }n\ge6]$.
\end{enumerate}
\end{theorem}

\paragraph{Comparison with characteristic $0$.} The complex counterparts are $\slie_n(\mathbb C)$, $\splie_{2m}(\mathbb C)$, $\solie_{2m}(\mathbb C)$ and $\solie_n(\mathbb C)$, and Hivert's values for them are the dimensions of their Borel subalgebras: $\binom n2+n-1$ for $\slie_n$, $m^2+m$ for $\splie_{2m}$, $m^2$ for $\solie_{2m}$ ($m\ge2$) and $\lfloor n^2/4\rfloor$ for $\solie_n$ ($n\ge3$). So Theorem~\ref{thm:main} says that in characteristic $2$ the value is the same for $\slie_n$ with $n$ odd, for $\splie_{2m}$, and for $\altlie_n$ with $n$ odd or $n=4$, and is larger by exactly $1$ for $\slie_n$ with $n$ even, for $\solie_{2m}$ with $m\ge2$, and for $\altlie_n$ with $n$ even, $n\ge6$. These are the right comparisons for the following reasons. The four algebras are the reductions modulo $2$ of $\slie_n(\mathbb Z)$ and of the integral matrices $X$ with $X^{\T}G+GX=0$ for $G=\left(\begin{smallmatrix}0&I\\ -I&0\end{smallmatrix}\right)$, $G=\left(\begin{smallmatrix}0&I\\ I&0\end{smallmatrix}\right)$ and $G=I_n$ respectively. In the last three cases $X^{\T}=-GXG^{-1}$, hence $\tr(YXZ)=\tr(Z^{\T}X^{\T}Y^{\T})=-\tr(XYZ)$ and $\tr([X,Y]Z)=2\tr(XYZ)$, so $t$ is the reduction of half the form $\tr([X,Y]Z)$. Over $\mathbb C$ the trace form $\tr(XY)$ is a nonzero multiple of the Killing form on $\slie_n$, $\splie_{2m}$ and $\solie_n$, $n\ge3$ (it is invariant and nonzero, which suffices on a simple algebra; $\solie_4(\mathbb C)$ is the sum of two simple ideals exchanged by conjugation with a reflection, which preserves the trace form), so Hivert's form is a nonzero multiple of $\tr([X,Y]Z)$.

\paragraph{Scope.} Each part gives the exact largest dimension of a linear subspace on which the form vanishes identically, over every field of characteristic $2$ and for every $n$ or $m$ in the stated range. Parts (c) and (d) concern two different reductions of the even orthogonal algebra, and they differ: $\nu(\solie_4(K),t)=5$ and $\nu(\altlie_4(K),t)=4$. For odd $n$, $\altlie_n(K)$ is the reduction of $\solie_n(\mathbb Z)$ for the form $I_n$; the note does not treat the Lie algebra of the orthogonal group of a nondegenerate quadratic form in an odd number of variables. The theorem does not describe the null subspaces of largest dimension or their orbits, and it does not give anything in odd characteristic or for the exceptional types.

\medskip
A graph on the vertex set $\{1,\dots,n\}$ is identified with its adjacency matrix in $\altlie_n(\Ftwo)$, a space of dimension $\binom n2$. A \emph{parity decision tree} queries, at each node, the parity of the number of edges of the input graph in a set of vertex pairs that depends on the earlier answers; its depth is the largest number of queries on an input.

\begin{theorem}\label{thm:tri}
For $n\ge1$ let $f_n(X)\in\Ftwo$ be the parity of the number of triangles of the graph $X\in\altlie_n(\Ftwo)$, and let $c(n)$ be the least codimension of an affine subspace of $\altlie_n(\Ftwo)$ on which $f_n$ is constant.
\begin{enumerate}[(a)]
\item For every $n\ge1$: $\binom n2-\lfloor n^2/4\rfloor-[n\text{ even and }n\ge6]\le c(n)\le\binom n2-\lfloor n^2/4\rfloor$. Hence $c(2k+1)=k^2$ for every $k\ge0$, $c(2)=0$, $c(4)=2$, and $k^2-k-1\le c(2k)\le k^2-k$ for every $k\ge3$.
\item For every odd $k\ge3$: $c(2k)=k^2-k-1$; there is a linear space of graphs on $2k$ vertices, of dimension $k^2+1$, every member of which has an even number of triangles.
\item For every $n\ge1$, every parity decision tree that computes $f_n$ has depth at least $c(n)$.
\end{enumerate}
\end{theorem}

\paragraph{Scope.} The space of subgraphs of the complete bipartite graph $K_{\lceil n/2\rceil,\lfloor n/2\rfloor}$ has dimension $\lfloor n^2/4\rfloor$ and consists of triangle-free graphs; part~(a) says that no affine space of graphs with constant triangle parity is larger when $n$ is odd or $n\le4$, and that for even $n\ge6$ it is larger by at most one dimension. For even $k\ge4$ this note proves only the two-sided bound of part~(a) for $c(2k)$. Part~(c) is a lower bound for one function in one model; it does not bound the size of a parity decision tree.

\paragraph{Idea of the proof.} The null subspaces of a fixed dimension form a closed subvariety of a Grassmannian, stable under a maximal torus that preserves the form, so by Borel's fixed-point theorem it suffices to bound torus-stable null subspaces. For $\slie_n$, $\splie_{2m}$, $\solie_{2m}$ and $\altlie_n$ with $n$ odd, every weight space of a nonzero weight is a line, and such a subspace is spanned by the root vectors of a set $S$ of roots and a subspace $V_0$ of the zero-weight space (the weights of the torus, Section~\ref{sec:settings}), and it is null exactly when no three distinct elements of $S$ sum to $0$ and $V_0$ lies in the kernel of one linear form for each pair $\pm\alpha\subseteq S$. In characteristic $0$ this form is $\alpha$ itself. Modulo $2$ the roots $e_i+e_j$ and $e_i-e_j$ give the same form $z_i+z_j$, so two opposite pairs can cost a single dimension of $V_0$; a counting theorem for the root system $D_m$ (Theorem~\ref{thm:Dm}) shows that the resulting gain is at most $1$. For $\slie_n$ the gain arises because the trace-zero condition is void on diagonal matrices that are constant on blocks of even size. For $\altlie_n$ with $n$ even some weight spaces are planes, and Proposition~\ref{prop:even} reduces that case to $\solie_{n-2}$ with the help of a larger solvable group.

\paragraph{Proof map.} Lemma~\ref{lem:borel} reduces every upper bound to torus-stable subspaces; Lemma~\ref{lem:struct} and Corollary~\ref{cor:crit} turn nullity into conditions on $(S,V_0)$; Theorem~\ref{thm:Dm} bounds the count for $D_m$ and gives part~(c), and part~(b) follows from it by removing long roots (Section~\ref{sec:sp}); part~(a) is a separate count on digraphs (Section~\ref{sec:sl}); part~(d) uses Lemma~\ref{lem:Bk} for odd $n$ and Proposition~\ref{prop:even}, which reduces even $n$ to part~(c).

\paragraph{Credit and priority.} The notion of a null subspace, the characteristic-$0$ theorem and the passage to torus-stable subspaces described by a root set and a part of the Cartan subalgebra are Hivert's \cite[Definition~1.2 and Section~2]{Hi11}, who degenerates along a one-parameter subgroup. Borel's fixed-point theorem \cite{Bo91,Hu75} is used for a Grassmannian of subspaces of a Lie algebra, in arbitrary characteristic, by Draisma, Kraft and Kuttler \cite[Section~1 and Lemma~1]{DKK06}, who bound spaces of nilpotent elements. To our knowledge, Theorems~\ref{thm:main} and~\ref{thm:tri} have not been stated before.

\section{Torus-stable null subspaces}\label{sec:prelim}

\subsection{Chains}\label{sec:chains}

\begin{lemma}\label{lem:chain}
Let $\beta(u,v)=u^{\T}Gv$ be a bilinear form on $K^N$ with Gram matrix $G$, and put $M(a,c)=ac^{\T}G$ for $a,c\in K^N$. Then $M(a,c)M(a',c')=\beta(c,a')M(a,c')$ and $\tr M(a,c)=\beta(c,a)$, so
\begin{equation}\label{eq:chain}
\tr\bigl(M(a_1,c_1)M(a_2,c_2)M(a_3,c_3)\bigr)=\beta(c_1,a_2)\,\beta(c_2,a_3)\,\beta(c_3,a_1).
\end{equation}
If $g\in GL_N(K)$ preserves $\beta$, then $gM(a,c)g^{-1}=M(ga,gc)$.
\end{lemma}

\begin{proof}
$ac^{\T}Ga'c'^{\T}G=(c^{\T}Ga')\,ac'^{\T}G$ and $\tr(ac^{\T}G)=c^{\T}Ga$. If $g^{\T}Gg=G$ then $Gg^{-1}=g^{\T}G$, so $g\,ac^{\T}G\,g^{-1}=(ga)(gc)^{\T}G$.
\end{proof}

For $x,y\in K^N$ put $x\wedge y=M(x,y)+M(y,x)$ and $x^{[2]}=M(x,x)$; then $x\wedge x=0$. If $x_1,\dots,x_N$ is a basis of $K^N$, the matrices $x_ix_j^{\T}+x_jx_i^{\T}$ ($i<j$) form a basis of $\Alt_N(K)$, and together with the $x_ix_i^{\T}$ a basis of $\Sym_N(K)$. So with $G=J$ the $x_i\wedge x_j$ form a basis of $\solie_{2m}(K)$ and, with the $x_i^{[2]}$, of $\splie_{2m}(K)$; with $G=I_n$ and $\beta=b$, the dot product $b(u,v)=\sum_iu_iv_i$, they form a basis of $\altlie_n(K)$. For a basis element $X$ let $P(x\wedge y)=\{(x,y),(y,x)\}$ and $P(x^{[2]})=\{(x,x)\}$, so that $X=\sum_{(a,c)\in P(X)}M(a,c)$.

On each of the three algebras $t$ is symmetric and alternating, that is, $t(X,X,Z)=0$. For $\altlie_n$: $\tr(XYZ)=\tr(Z^{\T}Y^{\T}X^{\T})=\tr(ZYX)$, which with cyclic invariance gives symmetry, and $\tr(X^2Z)=\sum_{i\ne j}(X^2)_{ij}Z_{ij}=0$, the summand being symmetric in $i,j$. For $\splie_{2m}$: $X^{\T}=JXJ$ gives symmetry in the same way, and for $X=SJ$, $Z=S'J$ the matrix $SJS$ is in $\Alt_{2m}(K)$ (its $i$th diagonal entry is $\sum_{a\ne b}S_{ia}J_{ab}S_{ib}=0$), so $\tr(X^2Z)=\tr\bigl((SJS)(JS'J)\bigr)=0$ as before. Both properties pass to $\solie_{2m}(K)\subseteq\splie_{2m}(K)$. The form $w$ on $\slie_n$ is alternating, and symmetric because $w(Y,X,Z)=-w(X,Y,Z)$ and $w$ is cyclically invariant. Consequently a subspace is null as soon as the form vanishes on every triple of distinct elements of a basis.

\subsection{The fixed-point reduction}

\begin{theorem}[Borel {\cite[Theorem~10.4]{Bo91}}, {\cite[Section~21.2]{Hu75}}]\label{thm:borel}
A connected solvable linear algebraic group over an algebraically closed field that acts morphically on a nonempty complete variety has a fixed point.
\end{theorem}

\begin{lemma}\label{lem:borel}
Let $L$ be a finite-dimensional vector space over $\Kb$ with a trilinear form $\tau$, and let a connected solvable linear algebraic group $G$ act on $L$ through a morphism of algebraic groups $G\to GL(L)$ whose image preserves $\tau$. If $L$ has a null subspace of dimension $d$, then it has a $G$-stable null subspace of dimension $d$.
\end{lemma}

\begin{proof}
On the chart of the Grassmannian of $d$-dimensional subspaces that consists of the row spaces of matrices $(I_d\mid M)$ in some ordering of the coordinates, nullity of the row space is the vanishing of the polynomials $\tau(r_i,r_j,r_l)$ in the entries of $M$, where $r_1,\dots,r_d$ are the rows. So the null subspaces of dimension $d$ form a closed subset of the Grassmannian, which is a nonempty projective variety on which $G$ acts. Apply Theorem~\ref{thm:borel}.
\end{proof}

If $V$ is a null subspace of $L$ over $K$, then $V\otimes_K\Kb$ is a null subspace over $\Kb$ of the same dimension. So every upper bound proved over $\Kb$ holds over $K$, and each part of Theorem~\ref{thm:main} follows from an upper bound over $\Kb$ and a null subspace of the stated dimension spanned by matrices with entries in $\Ftwo$: matrices with entries in $\Ftwo$ that are linearly independent over $\Ftwo$ stay independent over $K$, and the form takes values in $\Ftwo$ on them, so the span of such a basis is null over every $K$ as soon as the form vanishes on its basis triples (by the end of Section~\ref{sec:chains}, triples of distinct basis elements suffice).

\subsection{Three settings with a self-dual basis}\label{sec:settings}

We fix a basis $\mathcal B$ of $\Kb^N$, an involution $x\mapsto x^*$ of $\mathcal B$ with $\beta(x,y)=[y=x^*]$ for $x,y\in\mathcal B$, and weights $\wt(x)\in\mathbb Z^m$ with $\wt(x^*)=-\wt(x)$, as follows; $e_1,\dots,e_m$ is the standard basis of $\mathbb Z^m$.
\begin{itemize}
\item[(C)] $L=\splie_{2m}(\Kb)$, $\beta=\omega$, $\mathcal B$ the standard basis $x_{+i}$, $x_{-i}$ ($i\le m$; the $i$th and $(m+i)$th unit vectors), $x_{\pm i}^*=x_{\mp i}$, $\wt(x_{\pm i})=\pm e_i$.
\item[(D)] $L=\solie_{2m}(\Kb)$, with the same $\beta$, $\mathcal B$ and weights.
\item[(B)] $L=\altlie_{2k+1}(\Kb)$, $m=k$, $\beta=b$. Let $\ell(u)=\sum_iu_i$, $o$ the all-ones vector, and $H$ the space of vectors $u\in\Ftwo^{2k+1}$ with $\ell(u)=0$. On $H$ the form $b$ is alternating, because $b(u,u)=\ell(u)$, and nondegenerate, because $\Ftwo^{2k+1}=H\oplus\Ftwo o$ with $b(o,H)=0$. Take a symplectic basis $x_{+i},x_{-i}$ ($i\le k$) of $H$, that is, $b(x_{+i},x_{-i})=1$ and all other values $0$, and $\mathcal B=\{x_{\pm i}\}\cup\{o\}$ with $o^*=o$ ($b(o,o)=1$), $\wt(o)=0$.
\end{itemize}
For $s\in(\Kb^{\times})^m$ let $\tau_s$ be the linear map with $\tau_sx=s^{\wt(x)}x$ for $x\in\mathcal B$. It preserves $\beta$, so by Lemma~\ref{lem:chain} conjugation by $\tau_s$ maps $L$ to itself, preserves $t$, and multiplies $x\wedge y$ by $s^{\wt(x)+\wt(y)}$ and $x^{[2]}$ by $s^{2\wt(x)}$. Let $T$ be the torus of these conjugations. Its weights on $L$ are $0$, on $W_0=\langle h_1,\dots,h_m\rangle$ with $h_i=x_{+i}\wedge x_{-i}$, and a set $\Phi$ of nonzero weights (\emph{roots}), each with a one-dimensional weight space spanned by a basis element $v_\alpha$:
\begin{itemize}
\item[(D)] $\Phi=D_m=\{\sigma e_i+\rho e_j:i<j,\ \sigma,\rho=\pm1\}$, with $v_{\sigma e_i+\rho e_j}=x_{\sigma i}\wedge x_{\rho j}$;
\item[(C)] $\Phi=C_m=D_m\cup\{\pm2e_i\}$, with also $v_{2\sigma e_i}=x_{\sigma i}^{[2]}$;
\item[(B)] $\Phi=B_k=D_k\cup\{\pm e_i\}$, with also $v_{\sigma e_i}=x_{\sigma i}\wedge o$.
\end{itemize}
The \emph{support} $\supp\alpha$ of a root is the set of indices at which it has a nonzero coefficient. A set $S\subseteq\Phi$ is \emph{sum-free} if it has no three distinct elements with sum $0$.

\begin{lemma}\label{lem:struct}
In each of the settings (B), (C), (D), for distinct basis elements $X_1,X_2,X_3$ of $L$:
\begin{enumerate}[(i)]
\item $t(v_\alpha,v_\beta,v_\gamma)=[\alpha+\beta+\gamma=0]$ for roots $\alpha,\beta,\gamma$;
\item $t(v_\alpha,v_\beta,h_l)=[\beta=-\alpha]\,[l\in\supp\alpha]$ for roots $\alpha,\beta$;
\item $t(X_1,X_2,X_3)=0$ if at least two of the three lie in $W_0$.
\end{enumerate}
\end{lemma}

The proof, a count of the nonzero terms of \eqref{eq:chain}, is in Appendix~\ref{app:struct}. A $T$-stable subspace of $L$ is the direct sum of its intersections with the weight spaces, so it has the form
\begin{equation}\label{eq:V}
V=\langle v_\alpha:\alpha\in S\rangle\oplus V_0,\qquad S\subseteq\Phi,\quad V_0\subseteq W_0 .
\end{equation}

\begin{corollary}\label{cor:crit}
The subspace \eqref{eq:V} is null if and only if $S$ is sum-free and, for every root $\alpha$ with $\alpha,-\alpha\in S$, the form $\lambda_\alpha\bigl(\sum_lz_lh_l\bigr)=\sum_{l\in\supp\alpha}z_l$ vanishes on $V_0$.
\end{corollary}

\begin{proof}
Since $t$ is symmetric, alternating and trilinear, $V$ is null if and only if $t$ vanishes on triples of distinct elements taken from $\{v_\alpha:\alpha\in S\}$ and a basis of $V_0$. By Lemma~\ref{lem:struct}, $t(v_\alpha,v_\beta,v_\gamma)$ is $1$ exactly for the zero-sum triples; $t(v_\alpha,v_\beta,z)$ for $z\in V_0$ is $0$ unless $\beta=-\alpha$, when it is $\lambda_\alpha(z)$; the other triples give $0$.
\end{proof}

For a sum-free $S$ we call a pair $\{\alpha,-\alpha\}$ of opposite roots \emph{missing} if neither root is in $S$ and \emph{full} if both are; $z(S)$ is the number of missing pairs. For a multigraph $\Gamma$ let $c(\Gamma)$ be its number of connected components (isolated vertices included) and $\mu(\Gamma)=|E(\Gamma)|-|V(\Gamma)|+c(\Gamma)\ge0$ its cycle rank. Deleting a vertex $i$ of degree $d(i)\ge1$ (edges counted with multiplicity) does not decrease the number of components, so
\begin{equation}\label{eq:mu}
\mu(\Gamma)-\mu(\Gamma-i)=d(i)-1+c(\Gamma)-c(\Gamma-i)\le d(i)-1 .
\end{equation}

\section{Sum-free sets of roots of \texorpdfstring{$D_m$}{Dm} and the split orthogonal algebra}\label{sec:Dm}

Let $S\subseteq D_m$ be sum-free. On every index pair $\{i,j\}$ there are two pairs of opposite roots: the pair of \emph{sign} $s\in\{\pm1\}$ is $\{e_i+se_j,-e_i-se_j\}$. Let $\Gamma(S)$ be the multigraph on $\{1,\dots,m\}$ with one edge $ij$, of sign $s$, for each full pair of sign $s$ on $\{i,j\}$. A \emph{double edge} is an index pair that carries all four roots $\pm e_i\pm e_j$. Put $\varphi(S)=\mu(\Gamma(S))-z(S)$. For example, $D_2=\{\pm e_1\pm e_2\}$ has the two pairs $\pm(e_1+e_2)$ (sign $+1$) and $\pm(e_1-e_2)$ (sign $-1$); the set $S=D_2$ is sum-free (any three of the four roots sum to a root), both pairs are full, $\Gamma(S)$ is a double edge on $\{1,2\}$, $z(S)=0$ and $\varphi(S)=\mu(\Gamma(S))=2-2+1=1$; the set $\{e_1+e_2,e_1-e_2\}$ has no full pair and no missing pair, and $\varphi=0$.

In setting (D) the forms $\lambda_\alpha$ of the full pairs are the forms $z_i+z_j$, $ij\in E(\Gamma(S))$, and their common kernel is the space of $z$ that are constant on the components of $\Gamma(S)$. There are $m(m-1)$ pairs of opposite roots, and a full pair contributes two roots to $S$, a missing pair none and every other pair one, so $|S|=m(m-1)-z(S)+|E(\Gamma(S))|$, and by Corollary~\ref{cor:crit} a null subspace \eqref{eq:V} has
\begin{equation}\label{eq:dimD}
\dim V\le|S|+c(\Gamma(S))=m^2+\varphi(S),
\end{equation}
with equality when $V_0$ is the whole common kernel.

\begin{theorem}\label{thm:Dm}
For every $m\ge0$ and every sum-free $S\subseteq D_m$: $\varphi(S)\le1$, and $\varphi(S)\le0$ if $\Gamma(S)$ has no double edge.
\end{theorem}

\begin{lemma}\label{lem:F1}
Let $S\subseteq D_m$ be sum-free and $i,j,l$ distinct. If $\Gamma(S)$ has an edge $ij$ of sign $s$ and an edge $jl$ of sign $s'$, then the pair of sign $-ss'$ on $\{i,l\}$ is missing.
\end{lemma}

\begin{proof}
Let $a=e_i+se_j$ and $a'=e_j+s'e_l$, so $\pm a,\pm a'\in S$, and $r=a-sa'=e_i-ss'e_l$. If $r\in S$ then $r+(-a)+sa'=0$; if $-r\in S$ then $-r+a+(-sa')=0$. In both cases the three roots are in $S$ and have different supports, which contradicts sum-freeness.
\end{proof}

\begin{lemma}\label{lem:cross}
Let $S\subseteq D_m$ be sum-free, and let $\{i,j\}$ and $\{l,l'\}$ be disjoint double edges such that no pair on an index pair $\{x,y\}$ with $x\in\{i,j\}$, $y\in\{l,l'\}$ is full. Then at least one such pair is missing.
\end{lemma}

\begin{proof}
First let $y\notin\{i,j\}$ and suppose $S$ contains $\sigma e_y+\rho e_x$ and $-\sigma e_y+\rho'e_{x'}$ with $x,x'\in\{i,j\}$. If $x\ne x'$, their sum $\rho e_x+\rho'e_{x'}$ is a root on $\{i,j\}$, whose negative is in $S$, and the three roots have different supports; so $x=x'$. Now suppose that no pair between $\{i,j\}$ and $\{l,l'\}$ is missing. Then for each of the four index pairs $\{x,y\}$ the set $S$ contains exactly one root of each sign, two distinct roots in all. Among the four roots of $S$ joining $l$ to $i$ or $j$, a root to $i$ and a root to $j$ have the same coefficient at $l$, by the first step; since there are roots to both, all four have the same coefficient at $l$. By the first step applied to the double edge $\{l,l'\}$ and the index $i$, the four roots of $S$ joining $i$ to $l$ or $l'$ have the same coefficient at $i$. So the two roots of $S$ on $\{i,l\}$ have the same coefficients at $i$ and at $l$, and are equal: a contradiction.
\end{proof}

The proof removes one index (or two) at a time. By \eqref{eq:mu}, removing a vertex of degree $d$ lowers $\mu$ by at most $d-1$; at a vertex of least positive degree, Lemma~\ref{lem:F1} supplies at least $d-1$ missing pairs at that vertex, which leave with it, so the removal does not lower $\varphi$, and induction applies. This fails only when a double edge forms a whole component of $\Gamma(S)$, which is where the excess $1$ comes from; Lemma~\ref{lem:cross} shows that two such components force a missing pair between them.

\begin{proof}[Proof of Theorem~\ref{thm:Dm}]
Induction on $m$. For $m\le1$ there are no roots and $\varphi=0$. Let $m\ge2$. If $\Gamma=\Gamma(S)$ has no edge, $\varphi(S)=-z(S)\le0$. Otherwise let $\delta$ be the least positive degree in $\Gamma$ and $i$ a vertex of degree $\delta$. For a vertex $x$ let $\zeta(x)$ be the number of missing pairs on the index pairs containing $x$, and for a set $U$ of indices let $S|_U$ be the set of roots of $S$ with support in $U$, a sum-free subset of the root system $D_{|U|}$ on $U$ with $\Gamma(S|_U)=\Gamma[U]$. We use two facts.

\emph{(1) Removal.} If $d(x)\ge1$ and $\zeta(x)\ge d(x)-1$, then $\varphi(S)\le\varphi(S|_{[m]\setminus\{x\}})$: the missing pairs of $S$ are those of $S|_{[m]\setminus\{x\}}$ and the $\zeta(x)$ pairs at $x$, and \eqref{eq:mu} bounds the change of $\mu$.

\emph{(2) Splitting.} If $[m]=U\sqcup W$ and no pair between $U$ and $W$ is full, then $\varphi(S)=\varphi(S|_U)+\varphi(S|_W)-z(U,W)$, where $z(U,W)$ is the number of missing pairs between $U$ and $W$: every pair of opposite roots lies on an index pair inside $U$, inside $W$ or between them, so $z(S)=z(S|_U)+z(S|_W)+z(U,W)$; and since no full pair joins $U$ to $W$, $\Gamma$ is the disjoint union of $\Gamma[U]$ and $\Gamma[W]$, and $\mu$ is additive.

\emph{Case A: $i$ has a neighbor $j$ joined to it by exactly one edge}, of sign $s$. Every other edge at $j$ is an edge $jl$ with $l\ne i$, of some sign $s'$, and by Lemma~\ref{lem:F1} the pair of sign $-ss'$ on $\{i,l\}$ is missing; different edges give different pairs. So $\zeta(i)\ge d(j)-1\ge\delta-1=d(i)-1$, and by (1) and induction $\varphi(S)\le1$, and $\varphi(S)\le0$ if $\Gamma$ has no double edge. If $\Gamma$ has an edge and no double edge, Case~A applies; this proves the second claim.

\emph{Case B: every neighbor of $i$ is joined to it by a double edge.} Fix a neighbor $j$. For each neighbor $l\ne i$ of $j$, Lemma~\ref{lem:F1} with both signs on $\{i,j\}$ and one edge $jl$ shows that both pairs on $\{i,l\}$ are missing. Writing $N(j)$ for the set of neighbors of $j$, this gives $\zeta(i)\ge2|N(j)\setminus\{i\}|\ge d(j)-2\ge\delta-2$. If $\zeta(i)\ge\delta-1$, we conclude by (1). Otherwise these are equalities: $d(j)=\delta$ and every edge at $j$ is part of a double edge. Then the count just made, with $j$ in the role of $i$ and $i$ as the fixed neighbor, gives $\zeta(j)\ge2|N(i)\setminus\{j\}|=d(i)-2=\delta-2$. Let $C$ be the component of $\Gamma$ that contains $i$ and $j$.

\emph{B1: $C\ne\{i,j\}$.} Then $m\ge3$. Remove $i$ and $j$. The pairs on $\{i,j\}$ are full, so the number of missing pairs at $i$ or $j$ is $\zeta(i)+\zeta(j)\ge2\delta-4$. The number of edges at $i$ or $j$ is $d(i)+d(j)-2=2\delta-2$, the double edge $ij$ being counted in both degrees, and the number of components does not decrease because $C\setminus\{i,j\}\ne\emptyset$; so $\mu(\Gamma)-\mu(\Gamma-\{i,j\})=(2\delta-2)-2+c(\Gamma)-c(\Gamma-\{i,j\})\le(2\delta-2)-2$, as in \eqref{eq:mu}. Hence $\varphi(S)\le\varphi(S|_{[m]\setminus\{i,j\}})\le1$ by induction.

\emph{B2: $C=\{i,j\}$.} If $m=2$ then $z(S)=0$ and $\mu(\Gamma)=2-2+1$, so $\varphi(S)=1$. If $m\ge3$ apply (2) with $U=\{i,j\}$ and $W=[m]\setminus U$; no pair between them is full, because $U$ is a component, and $\varphi(S|_U)=1$. If $\Gamma[W]$ has no double edge, $\varphi(S|_W)\le0$ by induction. If it has one, Lemma~\ref{lem:cross} gives $z(U,W)\ge1$ and induction gives $\varphi(S|_W)\le1$. In both cases $\varphi(S)\le1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(c)]
By Lemma~\ref{lem:borel} for $G=T$, \eqref{eq:dimD} and Theorem~\ref{thm:Dm}, $\nu(\solie_{2m}(\Kb),t)\le m^2+1$, and $\le m^2$ for $m=1$, where $D_1=\emptyset$. For every $m$ the set of roots $e_i\pm e_j$, $i<j$, has no zero-sum triple (the coefficient at the smaller index is $+1$) and no full pair, so with $V_0=W_0$ it gives a null subspace of dimension $m^2$. For $m\ge2$ let
\[
S_0=\{\pm e_1\pm e_2\}\cup\{-e_i\pm e_j:3\le i\le m,\ j<i\},\qquad V_0=\Bigl\{\sum\nolimits_lz_lh_l:z_1=z_2\Bigr\}.
\]
A zero-sum triple of distinct roots of $D_m$ has supports $\{x,y\},\{y,l\},\{x,l\}$ for three indices $x<y<l$ (Appendix~\ref{app:struct}), and its two roots at $l$ have opposite coefficients there; in $S_0$ every root with larger index $l\ge3$ has coefficient $-1$ at $l$. So $S_0$ is sum-free. Its full pairs are the two pairs on $\{1,2\}$, no pair is missing, and $\Gamma(S_0)$ is a double edge and $m-2$ isolated vertices: $\varphi(S_0)=1$, $V_0$ is the common kernel, and \eqref{eq:dimD} gives dimension $m^2+1$.
\end{proof}

\section{The symplectic algebra}\label{sec:sp}

\begin{proof}[Proof of Theorem~\ref{thm:main}(b)]
The roots $e_i\pm e_j$ ($i<j$) and $2e_i$ of $C_m$ are positive on the linear form $\sum_i(m+1-i)z_i$, so they have no zero-sum triple and no full pair, so with $V_0=W_0$ they give a null subspace of dimension $m^2+m$ (Corollary~\ref{cor:crit}). For the upper bound, by Lemma~\ref{lem:borel} for $G=T$ it suffices to bound a null subspace $V$ of the form \eqref{eq:V} in setting (C). The roots $\pm2e_i$ are \emph{long}, the others \emph{short}. There are $m^2$ pairs of opposite roots; let $d(S)$ be the number of full pairs, $I$ the set of indices $i$ with $\pm2e_i\in S$, and $\Gamma$ the multigraph of the full short pairs, as in Section~\ref{sec:Dm}. The forms of the full pairs are $z_i$ ($i\in I$) and $z_i+z_j$ ($ij\in E(\Gamma)$), and the dimension of their common kernel is the number $c_{\mathrm f}$ of components of $\Gamma$ that contain no index of $I$. So $\dim V\le m^2-z(S)+d(S)+c_{\mathrm f}=m^2+m+\gamma(S)$, where
\[
\gamma(S)=d(S)-z(S)+c_{\mathrm f}-m ,
\]
and we show $\gamma(S)\le0$ for every sum-free $S\subseteq C_m$, by induction on $m$; for $m=0$, $\gamma=0$. Step~1 removes an index $i$ with $\pm2e_i\in S$; Step~2, when there is none, reduces to Theorem~\ref{thm:Dm}.

\emph{Step 1: $I\ne\emptyset$.} Let $i\in I$. For $j\ne i$ and $\sigma=\pm1$, the roots $2\sigma e_i$, $-\sigma e_i+e_j$, $-\sigma e_i-e_j$ sum to $0$, so $S$ contains at most one root on $\{i,j\}$ with coefficient $+1$ at $i$ and at most one with coefficient $-1$. Hence if one pair on $\{i,j\}$ is full, the other is missing: with $d(i)$ the degree of $i$ in $\Gamma$ and $\zeta(i)$ the number of missing short pairs at $i$, $\zeta(i)\ge d(i)$. Let $S'$ be the set of roots of $S$ whose support does not contain $i$, a sum-free subset of $C_{m-1}$. Passing from $S'$ to $S$ adds $d(i)+1$ full pairs, $\zeta(i)$ missing pairs and one index, and does not increase $c_{\mathrm f}$: the components of $\Gamma$ that avoid $i$ are components of $\Gamma-i$ with the same indices of $I$, the component of $i$ is not counted because it contains $i\in I$, and the components of $\Gamma-i$ that lie in it may be counted for $S'$ but are not counted for $S$. So $\gamma(S)\le\gamma(S')+d(i)+1-\zeta(i)-1\le\gamma(S')\le0$.

\emph{Step 2: $I=\emptyset$.} Then $c_{\mathrm f}=c(\Gamma)$ and $\gamma(S)=\varphi(S\cap D_m)-z_{\mathrm{long}}$, where $z_{\mathrm{long}}$ is the number of missing long pairs. If $\Gamma$ has no double edge, $\varphi\le0$ by Theorem~\ref{thm:Dm}. If $\{i,j\}$ is a double edge, the zero-sum triples of Step~1 show $\pm2e_i,\pm2e_j\notin S$, so $z_{\mathrm{long}}\ge2$ and $\gamma(S)\le1-2$.
\end{proof}

\section{The special linear algebra}\label{sec:sl}

\begin{proof}[Proof of Theorem~\ref{thm:main}(a)]
Let $E_{ij}$ be the matrix units and $\mathfrak h$ the trace-zero diagonal matrices, of dimension $n-1$. The torus of diagonal matrices of determinant $1$ acts on $\slie_n(\Kb)$ by conjugation and preserves $w$; its weight spaces are the lines $\Kb E_{ij}$, $i\ne j$, with pairwise different nonzero weights, and $\mathfrak h$. By Lemma~\ref{lem:borel} it suffices to bound torus-stable null subspaces. The values of $w$ on distinct basis elements are $w(E_{ij},E_{jl},E_{li})=1$ for distinct $i,j,l$, $w(E_{ij},E_{ji},d)=d_i+d_j$ for diagonal $d$, and $0$ on all other triples, which either have weights with nonzero sum or lie in $\mathfrak h$, where matrices commute. A torus-stable subspace is $V=\langle E_{ij}:(i,j)\in S\rangle\oplus V_0$ with $V_0\subseteq\mathfrak h$; regard $S$ as a digraph on $\{1,\dots,n\}$. As in Corollary~\ref{cor:crit}, $V$ is null if and only if $S$ has no directed triangle and $d_i=d_j$ on $V_0$ whenever both arcs between $i$ and $j$ are in $S$. Let $\Gamma$ be the graph of these digons (pairs $\{i,j\}$ with both arcs $(i,j),(j,i)$ in $S$) and $z(S)$ the number of pairs $\{i,j\}$ with no arc. Then $|S|=\binom n2-z(S)+|E(\Gamma)|$, and $V_0$ lies in the space of trace-zero $d$ that are constant on the components of $\Gamma$. The trace of such a $d$ is $\sum_C|C|d_C$, a nonzero form unless every component has even size, so
\[
\dim V\le\binom n2+n-1+\mu(\Gamma)-z(S)+[\text{every component of $\Gamma$ has even size}],
\]
with equality when $V_0$ is that whole space.

We show $\mu(\Gamma)\le z(S)$ by induction on $n$; this is clear if $\Gamma$ has no edge. Otherwise let $i$ be a vertex of least positive degree and $j$ a neighbor. For every other neighbor $l$ of $j$ there is no arc between $i$ and $l$, since with the digons $ij$ and $jl$ an arc in either direction closes a directed triangle. So at least $d(j)-1\ge d(i)-1$ pairs at $i$ carry no arc, and by \eqref{eq:mu} removing $i$ does not decrease $\mu(\Gamma)-z(S)$; the claim follows from the induction hypothesis.

Every component of even size forces $n$ even, so $\nu(\slie_n(\Kb),w)\le\binom n2+n-1+[n\text{ even}]$. The upper triangular matrices of trace $0$ ($S=\{(i,j):i<j\}$, $V_0=\mathfrak h$) are null of dimension $\binom n2+n-1$. For even $n$ take the digons on $\{1,2\},\{3,4\},\dots$, an arc from each vertex to every vertex of a later pair, and $V_0$ the diagonal matrices constant on the pairs. A directed triangle would have two vertices in one pair, since the arcs between different pairs point to the later pair; but the two arcs between a pair and a third vertex are both directed to the pair or both from it. So this space is null, with $\mu(\Gamma)=z(S)=0$ and all components of size $2$: its dimension is $\binom n2+n$.
\end{proof}

\section{Symmetric matrices with zero diagonal}\label{sec:alt}

\begin{lemma}\label{lem:Bk}
For every $k\ge0$ and every sum-free $S\subseteq B_k$, let $\Gamma_0(S)$ be the multigraph on $\{0,1,\dots,k\}$ with an edge $ij$ for each full pair of $D_k$ on $\{i,j\}$ and an edge $i0$ for each full pair $\pm e_i$. Then $\mu(\Gamma_0(S))\le z(S)$.
\end{lemma}

The proof, an induction that removes one index as in Case~A above with two further cases, is in Appendix~\ref{app:Bk}.

\begin{proof}[Proof of Theorem~\ref{thm:main}(d) for odd $n=2k+1$]
In setting (B) the forms of the full pairs are $z_i+z_j$ for the edges $ij$ and $z_i$ for the edges $i0$ of $\Gamma_0(S)$; with $z_0=0$ their common kernel is the space of $z$ constant on the components and $0$ on the component of the vertex $0$, of dimension $c(\Gamma_0(S))-1$. There are $k^2$ pairs of opposite roots, so by Corollary~\ref{cor:crit} a null subspace \eqref{eq:V} has $\dim V\le k^2-z(S)+|E(\Gamma_0(S))|+c(\Gamma_0(S))-1=k^2+k+\mu(\Gamma_0(S))-z(S)\le k^2+k$ by Lemma~\ref{lem:Bk}. With Lemma~\ref{lem:borel} this is the upper bound. The roots $e_i\pm e_j$ ($i<j$) and $e_i$, which are positive on the linear form $\sum_i(k+1-i)z_i$, with $V_0=W_0$ give a null subspace of dimension $k^2+k$.
\end{proof}

For even $n=2k$ the vector $o$ satisfies $b(o,o)=0$, and the setting (B) is not available. Let $H'$ be the space of $u\in\Ftwo^{n}$ with $\ell(u)=0$ and $u_n=0$, of dimension $2k-2$. On $H'$ the form $b$ is alternating, because $b(u,u)=\ell(u)$, and nondegenerate, because the orthogonal complement of $H'$ in $\Ftwo^n$ is $\langle o,e\rangle$, with $e$ the $n$th unit vector, and this plane meets $H'$ only in $0$: $o$ has last coordinate $1$, and $e$ and $o+e$ have an odd number of ones. Let $\Lambda^2H'\subseteq\altlie_n(K)$ be the span of the $x\wedge y$ with $x,y\in H'$, and $\Cut=\{u\wedge o:u\in K^n\}$; over $\Ftwo$, $\Cut$ is the space of edge sets of the complete bipartite graphs between a vertex set and its complement, of dimension $n-1$.

\begin{proposition}\label{prop:even}
For every $k\ge2$: $\nu(\altlie_{2k}(K),t)=\nu(\solie_{2k-2}(K),t)+2k-1$. A symplectic basis of $H'$ identifies $(\Lambda^2H',t)$ with $(\solie_{2k-2}(K),t)$, and if $A\subseteq\Lambda^2H'$ is null of the largest dimension, then $A\oplus\Cut$ is a null subspace of $\altlie_{2k}(K)$ of the largest dimension.
\end{proposition}

The proof is in Appendix~\ref{app:even}; the upper bound applies Lemma~\ref{lem:borel} to a torus of rank $k-1$ extended by a unipotent group of dimension $2k-1$. With Theorem~\ref{thm:main}(c) the proposition gives $\nu(\altlie_{2k}(K),t)=(k-1)^2+[k\ge3]+2k-1=k^2+[k\ge3]$ for $k\ge2$, and $\altlie_2(K)$ is null of dimension $1$. This completes the proof of Theorem~\ref{thm:main}(d).

\section{Triangle parity}\label{sec:tri}

For graphs $X,Y\in\altlie_n(\Ftwo)$ let $g(X,Y)=\sum_{i<j}X_{ij}(Y^2)_{ij}$, the parity of the number of pairs formed by an edge $ij$ of $X$ and a common neighbor of $i$ and $j$ in $Y$, and $\langle X,Y\rangle=\sum_{i<j}X_{ij}Y_{ij}$. Then $f_n(X)=g(X,X)$, each triangle being counted three times. Expanding the product over the three edges of each triangle, and using $t(X,Y,Z)=\sum_{i,j,l\text{ distinct}}X_{ij}Y_{jl}Z_{li}$, we get for $X_1,\dots,X_r\in\altlie_n(\Ftwo)$
\begin{equation}\label{eq:cubic}
f_n(X_1+\dots+X_r)=\sum_if_n(X_i)+\sum_{i\ne j}g(X_i,X_j)+\sum_{i<j<l}t(X_i,X_j,X_l).
\end{equation}

\begin{lemma}\label{lem:third}
If $f_n$ is constant on an affine subspace $a+V$, then $V$ is null for $t$.
\end{lemma}

\begin{proof}
For $u,v,w\in V$ sum \eqref{eq:cubic} over the eight points $a+\sum_{x\in Q}x$, $Q\subseteq\{u,v,w\}$. Every term other than $t(u,v,w)$ occurs an even number of times, and the eight values of $f_n$ are equal, so $t(u,v,w)=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tri}(a) and (c)]
By Lemma~\ref{lem:third} and Theorem~\ref{thm:main}(d) for $K=\Ftwo$, an affine subspace on which $f_n$ is constant has dimension at most $\lfloor n^2/4\rfloor+[n\text{ even},\ n\ge6]$; the space of subgraphs of $K_{\lceil n/2\rceil,\lfloor n/2\rfloor}$ gives the upper bound for $c(n)$. The listed values follow from $\binom{2k+1}2-k^2-k=k^2$ and $\binom{2k}2-k^2=k^2-k$. For (c), the inputs that follow the same root-to-leaf path as a fixed input form an affine subspace, the solution set of at most as many linear equations as the depth, and $f_n$ is constant on it.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tri}(b)]
\emph{Plan.} We build a null subspace $A$ of $\Lambda^2H'$ of dimension $m^2+1$, a variant of the subspace in the proof of Theorem~\ref{thm:main}(c) with the indices grouped in blocks of two, and put $V_k=A\oplus\Cut$. We then show that $f_n$ vanishes on $V_k$: on $A$ by \eqref{eq:cubic}, whose cubic terms vanish because $A$ is null and whose quadratic terms cancel in pairs, and on $V_k$ because adding a complete bipartite graph does not change the triangle parity of a graph in $A$. For $k=3$ there is one block $\{1,2\}$, $S=\{\pm e_1\pm e_2\}$, $\dim A=5$ and $\dim V_3=5+5=10$, so $c(6)\le15-10=5$.

Let $k\ge3$ be odd, $n=2k$, $m=k-1$, and $x_{\pm i}$ ($i\le m$) a symplectic basis of $H'$; write $v_{\sigma e_i+\rho e_j}=x_{\sigma i}\wedge x_{\rho j}$ and $h_i=x_{+i}\wedge x_{-i}$. Group the indices into the blocks $\{1,2\},\{3,4\},\dots,\{m-1,m\}$ and let
\begin{align*}
S={}&\{\pm e_1\pm e_2\}\cup\{e_{2a-1}-e_{2a},\ -e_{2a-1}+e_{2a},\ e_{2a-1}+e_{2a}:2\le a\le m/2\}\\
&\cup\{e_j+e_x,\ e_j-e_x:x<j\text{ in different blocks}\},
\end{align*}
$A=\langle v_\alpha:\alpha\in S\rangle\oplus\langle h_{2a-1}+h_{2a}:1\le a\le m/2\rangle$ and $V_k=A\oplus\Cut$, over $\Ftwo$.

\emph{$S$ is sum-free.} Let $x<y<j$ be the indices of a zero-sum triple, so $j\ge3$; its two roots at $j$ have opposite coefficients there. A root of $S$ at $j\ge3$ whose other index is smaller has coefficient $+1$ at $j$, except $e_{j-1}-e_j$ for $j=2a$, $a\ge2$. So the triple consists of $e_{y}-e_j$ with $y=j-1$, a root $e_j+\rho e_x$, and $-e_{y}-\rho e_x$ with $x$ in another block than $y$; the last root has coefficient $-1$ at its larger index and is not in $S$.

\emph{Dimension.} The full pairs are both pairs on $\{1,2\}$ and the pairs $\pm(e_{2a-1}-e_{2a})$, $a\ge2$; their forms $z_{2a-1}+z_{2a}$ vanish on the $h_{2a'-1}+h_{2a'}$. By Corollary~\ref{cor:crit} and Proposition~\ref{prop:even}, $A$ is null. No pair is missing and $m/2+1$ pairs are full, so $|S|=m(m-1)+m/2+1$ and $\dim A=|S|+m/2=m^2+1$. A nonzero element of $\Cut$ has an edge at the vertex $n$ and the elements of $A$ have none, so $\dim V_k=m^2+1+n-1=k^2+1$.

\emph{$f_n=0$ on $A$.} By Lemma~\ref{lem:chain}, $v_\alpha^2=0$, $h_i^2=h_i$ and $h_ih_j=0$ for $i\ne j$, since $b(x,y)=[y=x^*]$ on the basis. So $g(X,v_\alpha)=0$ for every $X$, hence $f_n(v_\alpha)=0$, and for $h=h_{2a-1}+h_{2a}$ we have $h^2=h$ and $g(X,h)=\langle X,h\rangle$. For $u,v,u',v'\in\Ftwo^n$,
\begin{equation}\label{eq:pair}
\langle u\wedge v,u'\wedge v'\rangle=b(u,u')b(v,v')+b(u,v')b(v,u'),\qquad\langle u\wedge v,K_n\rangle=\ell(u)\ell(v)+b(u,v),
\end{equation}
where $K_n$ is the complete graph: the four terms of $\sum_{i<j}(u_iv_j+u_jv_i)(u'_iv'_j+u'_jv'_i)$ pair up into $\sum_{i\ne j}u_iu'_iv_jv'_j=b(u,u')b(v,v')+\sum_iu_iv_iu'_iv'_i$ and $\sum_{i\ne j}u_iv'_iv_ju'_j=b(u,v')b(v,u')+\sum_iu_iv_iu'_iv'_i$, and the two diagonal sums cancel; the second formula is $\sum_{i\ne j}u_iv_j$. By \eqref{eq:pair}, $\langle v_\alpha,h_l\rangle=0$, $\langle h_i,h_j\rangle=[i=j]$ and the number of edges of $h$ is even. So $f_n(h)=\langle h,h\rangle=0$ and $g(X,Y)+g(Y,X)=0$ for all basis elements $X\ne Y$ of $A$; since $A$ is null, \eqref{eq:cubic} gives $f_n=0$ on $A$.

\emph{$f_n=0$ on $V_k$.} Let $\alpha\in A$ and $\delta=u\wedge o$, the complete bipartite graph between the support $U$ of $u$ and its complement. Every vertex of $\alpha$ has even degree, because $(x\wedge y)o=\ell(y)x+\ell(x)y=0$ for $x,y\in H'$, and $\alpha$ has an even number of edges by \eqref{eq:pair}. Two vertices on the same side of $\delta$ have $|U|$ or $n-|U|$ common neighbors, which have the same parity, and two vertices on different sides have none; so $g(\alpha,\delta)$ is $|U|$ times the number of edges of $\alpha$ inside the two sides. That number is even: $\alpha$ has an even number of edges, and the number of its edges between the sides has the parity of $\sum_{x\in U}\deg_\alpha(x)$, which is even. Next, $g(\delta,\alpha)=\sum_x\deg_U(x)\deg_{U^c}(x)$, where $\deg_U(x)$ and $\deg_{U^c}(x)$ are the numbers of neighbors of $x$ in $U$ and outside $U$ in $\alpha$; these have equal parity, so $g(\delta,\alpha)\equiv\sum_x\deg_U(x)\equiv\sum_{x\in U}\deg_\alpha(x)\equiv0$. Finally $f_n(\delta)=0$, so by \eqref{eq:cubic} $f_n(\alpha+\delta)=f_n(\alpha)=0$. Thus $c(2k)\le\binom{2k}2-k^2-1=k^2-k-1$, which with (a) proves (b).
\end{proof}

\section*{Status}

Version~1, December 2026. No formal (Lean) proof accompanies this note. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search, computation) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the project and is responsible for this note. Anthropic's Claude models, through Claude Code, produced the results, proofs and text: Claude Opus 5.5 found and proved the theorems; Claude Fable 5.2 wrote this note and put the proofs in their present form; separate Claude Opus 5.5 and Claude Sonnet 5.5 sessions checked the statements and proofs, recomputed small cases, and read the note for privacy. These checks are not peer review.

\appendix

\section{Proof of the lemma on structure constants}\label{app:struct}

We prove Lemma~\ref{lem:struct}. Since $\beta(x,y)=[y=x^*]$ on $\mathcal B$, formula \eqref{eq:chain} shows that for basis elements $X_1,X_2,X_3$ of $L$ the value $t(X_1,X_2,X_3)$ is the parity of the number of \emph{chains}: triples of pairs $(a_r,c_r)\in P(X_r)$, $r=1,2,3$, with $a_2=c_1^*$, $a_3=c_2^*$ and $a_1=c_3^*$. A chain matches the six entries in dual pairs, so the weights of $X_1,X_2,X_3$ sum to $0$ when a chain exists.

\emph{Zero-sum triples.} Let $\alpha,\beta,\gamma$ be distinct roots with sum $0$. We claim that, after a permutation, there are $x,y,z\in\mathcal B$ with
\[
P(v_\alpha)\ni(x,y),\qquad P(v_\beta)\ni(y^*,z),\qquad P(v_\gamma)\ni(z^*,x^*),
\]
of one of three types: (1) $\alpha=\sigma e_i+\rho e_j$, $\beta=-\rho e_j+\pi e_l$, $\gamma=-\pi e_l-\sigma e_i$ with $i,j,l$ distinct, $x=x_{\sigma i}$, $y=x_{\rho j}$, $z=x_{\pi l}$; (2) in $B_k$: $\alpha=\sigma e_i+\rho e_j$, $\beta=-\rho e_j$, $\gamma=-\sigma e_i$, with $x,y$ as before and $z=o$; (3) in $C_m$: $\alpha=2\sigma e_i$, $\beta=-\sigma e_i+\pi e_l$, $\gamma=-\sigma e_i-\pi e_l$, with $x=y=x_{\sigma i}$ and $z=x_{\pi l}$. Indeed, if no root of the triple is of the form $\pm2e_i$, every index lies in the support of none or two of the three roots, since a sum of one or three coefficients $\pm1$ is not $0$. If the three roots are in $D_m$, two of them cannot have the same support $\{i,j\}$ (their sum would be $0$ or $\pm2e_i$ or $\pm2e_j$), so the supports are $\{i,j\},\{j,l\},\{l,i\}$ for three indices, which is type~(1). If some are of the form $\pm e_i$, the number of such roots is even, hence two, at different indices $i\ne j$ (otherwise the third root would be $0$ or $\mp2e_i$), and the third root has support $\{i,j\}$: type~(2). If $\alpha=2\sigma e_i$, then $\beta+\gamma=-2\sigma e_i$; $\beta$ and $\gamma$ are not of the form $\pm2e_j$, so they have a common support $\{i,l\}$, coefficient $-\sigma$ at $i$ and opposite coefficients at $l$: type~(3).

In each type $(x,y),(y^*,z),(z^*,x^*)$ is a chain, and it is the only one. A chain with $(a_1,c_1)=(x,y)$ has $a_2=y^*$; the other entry of $v_\beta$ is $z\ne y^*$, so $c_2=z$, $a_3=z^*$ and $c_3=x^*$. A chain with $(a_1,c_1)=(y,x)$ and $y\ne x$ would need $x^*$ among the entries $y^*,z$ of $v_\beta$, but $x^*\ne y^*$ and $z\ne x^*$ in types (1) and (2). So $t(v_\alpha,v_\beta,v_\gamma)=1$. If the weights do not sum to $0$ there is no chain. This proves part (i) of the lemma.

\emph{Part (ii) of the lemma.} If $\beta\ne-\alpha$ the weights do not sum to $0$. Let $v_\alpha$ have entries $x,y$ (with $y=x$ if $\alpha=\pm2e_i$), so that $v_{-\alpha}$ has entries $x^*,y^*$. A chain for $(v_\alpha,v_{-\alpha},h_l)$ with $(a_1,c_1)=(x,y)$ has $a_2=y^*$, $c_2=x^*$, $a_3=x$, $c_3=x^*$, and exists if and only if $(x,x^*)\in P(h_l)$, that is, $x\in\{x_{+l},x_{-l}\}$. When $y\ne x$, a chain with $(a_1,c_1)=(y,x)$ has $a_2=x^*$, $c_2=y^*$, $a_3=y$, $c_3=y^*$, and exists if and only if $y\in\{x_{+l},x_{-l}\}$. The entries $x,y$ different from $o$ have the indices in $\supp\alpha$, which are distinct, so the number of chains is $[l\in\supp\alpha]$.

\emph{Part (iii) of the lemma.} A triple with exactly two elements of $W_0$ has nonzero weight sum. In a chain for $(h_i,h_j,h_l)$ the pair $(a_1,c_1)$ is $(x,x^*)$ with $x=x_{\pm i}$, so $a_2=x$ is an entry of $h_j$ and $j=i$; so distinct $h_i,h_j,h_l$ have no chain.

\section{Sum-free sets of roots of \texorpdfstring{$B_k$}{Bk}}\label{app:Bk}

We prove Lemma~\ref{lem:Bk}. The proof follows Case~A of the proof of Theorem~\ref{thm:Dm}: it finds an index $i\ge1$ at which the missing pairs pay for all edges but one, and removes it. The short roots $\pm e_i$ give three further rules (F2)--(F4) that force missing pairs, and the Claim below finds the index in three cases. Let $S\subseteq B_k$ be sum-free and $\Gamma_0=\Gamma_0(S)$. The roots $\pm e_i\pm e_j$ are \emph{long}, the roots $\pm e_i$ \emph{short}; long pairs have signs as in Section~\ref{sec:Dm}, and Lemma~\ref{lem:F1} holds for $S$ with the same proof. Write $i\sim0$ if the short pair at $i$ is full. Three more rules produce missing pairs.
\begin{itemize}
\item[(F2)] If the pair of sign $s$ on $\{i,j\}$ is full and $j\sim0$, the short pair at $i$ is missing: $e_i+(-e_i-se_j)+se_j=0$ and $-e_i+(e_i+se_j)+(-se_j)=0$.
\item[(F3)] If $i\sim0$ and $l\sim0$ with $i\ne l$, both long pairs on $\{i,l\}$ are missing: $(\sigma e_i+\rho e_l)+(-\sigma e_i)+(-\rho e_l)=0$.
\item[(F4)] If $\{i,j\}$ is a double edge, the short pair at $i$ or the short pair at $j$ is missing: if $\sigma e_i,\rho e_j\in S$ then $\sigma e_i+\rho e_j+(-\sigma e_i-\rho e_j)=0$.
\end{itemize}
For $i\ge1$ let $\zeta(i)$ be the number of missing pairs among the long pairs at $i$ and the short pair at $i$, and $d(i)$ the degree of $i$ in $\Gamma_0$; let $N(i)$ be the set of neighbors of $i$.

\emph{Claim. If $\Gamma_0$ has an edge, some $i\ge1$ has $d(i)\ge1$ and $\zeta(i)\ge d(i)-1$.} Every edge has an end in $\{1,\dots,k\}$; let $\delta$ be the least positive degree of a vertex $i\ge1$, and fix such an $i$ with $d(i)=\delta$.

\emph{Case A: $i$ has a neighbor $j\ge1$ joined to it by exactly one edge}, of sign $s$. Each other edge at $j$ gives a missing pair at $i$: an edge $jl$ of sign $s'$ with $l\notin\{0,i\}$ the long pair of sign $-ss'$ on $\{i,l\}$ (Lemma~\ref{lem:F1}), and the edge $j0$ the short pair at $i$ (F2). Different edges give different pairs, so $\zeta(i)\ge d(j)-1\ge\delta-1$.

\emph{Case B: $i$ has no neighbor $j\ge1$.} Then its only edge is $i0$, $d(i)=1$ and $\zeta(i)\ge0$.

\emph{Case C: $i$ has a neighbor $j\ge1$, and every such neighbor is joined to $i$ by a double edge.} Fix one such $j$. For $l\in N(j)\setminus\{0,i\}$ both long pairs on $\{i,l\}$ are missing (Lemma~\ref{lem:F1} with both signs on $\{i,j\}$), and if $j\sim0$ the short pair at $i$ is missing (F2). The edges at $j$ are the two edges to $i$, at most two to each $l\in N(j)\setminus\{0,i\}$, and the edge to $0$ if $j\sim0$, so
\[
\zeta(i)\ \ge\ 2|N(j)\setminus\{0,i\}|+[j\sim0]\ \ge\ d(j)-2\ \ge\ \delta-2 .
\]
If $\zeta(i)\ge\delta-1$ the claim holds for $i$. Otherwise equality holds throughout: $d(j)=\delta$, and every neighbor $l\ge1$ of $j$ is joined to $j$ by a double edge. Then $d(i)=2|N(i)\setminus\{0\}|+[i\sim0]$ and $d(j)=2|N(j)\setminus\{0\}|+[j\sim0]$ are both $\delta$, so $[i\sim0]=[j\sim0]$. They are not both $1$: by (F2), $i\sim0$ and a full pair on $\{i,j\}$ make the short pair at $j$ missing. So $i\not\sim0$ and $j\not\sim0$, and the count above used long pairs only. By (F4) the short pair at $i$ or at $j$ is missing. If it is the pair at $i$, then $\zeta(i)\ge\delta-1$, contrary to the assumption. If it is the pair at $j$, the count above with $i$ and $j$ exchanged, which is allowed because $j$ also has degree $\delta$ and only double edges to its neighbors $\ge1$, gives $\zeta(j)\ge2|N(i)\setminus\{0,j\}|+1=(d(i)-2)+1=d(j)-1$, and the claim holds for $j$.

\emph{Induction on $k$.} For $k=0$ there are no roots and $\mu(\Gamma_0)=0$. If $\Gamma_0$ has no edge, $\mu(\Gamma_0)=0\le z(S)$. Otherwise take $i$ from the claim and let $S'$ be the set of roots of $S$ whose support does not contain $i$, a sum-free subset of $B_{k-1}$ with $\Gamma_0(S')=\Gamma_0-i$ and $z(S)=z(S')+\zeta(i)$. By \eqref{eq:mu} and the induction hypothesis, $\mu(\Gamma_0)\le\mu(\Gamma_0-i)+d(i)-1\le z(S')+\zeta(i)=z(S)$.

\section{Even size: the reduction to the split orthogonal algebra}\label{app:even}

We prove Proposition~\ref{prop:even}. \emph{Overview.} The lower bound adds the cut space to a null subspace of $\Lambda^2H'$, using the identity \eqref{eq:cutform}. For the upper bound, a torus $T$ of rank $m=k-1$ and a unipotent group $R$ of dimension $2k-1$ together preserve $b$, and Lemma~\ref{lem:borel} gives a null subspace $V$ of the largest dimension that is stable under both. It splits into a root part for $D_m$, its parts in the planes $W_{\sigma e_i}=\langle x\wedge o,x\wedge e\rangle$ and a zero-weight part. Stability under $R$ (statements (U) and (R)) and four values of $t$ ((T1)--(T4)) show that at most one of these $2m$ planes lies in $V$, and a count gives $\dim V\le\nu(\solie_{2m},t)+2m+1$. For example, for $n=4$ one may take $x_{+1}=(1,1,0,0)$ and $x_{-1}=(0,1,1,0)$; then $\Lambda^2H'$ is the line spanned by the triangle on $\{1,2,3\}$, $\Cut$ has dimension $3$, and $\nu(\altlie_4(K),t)=\nu(\solie_2(K),t)+3=4$.

Let $n=2k\ge4$, $m=k-1$, $e$ the $n$th unit vector, and $x_{\pm i}$ ($i\le m$) a symplectic basis of $H'$. Then $x_{\pm1},\dots,x_{\pm m},o,e$ is a basis of $K^n$, and the only nonzero values of $b$ on pairs of basis vectors are
\begin{equation}\label{eq:gram}
b(x_{+i},x_{-i})=1,\qquad b(o,e)=1,\qquad b(e,e)=1,
\end{equation}
because $b(o,o)=n=0$, $b(o,u)=\ell(u)$ and $b(e,u)=u_n$. Write $x^*$ for $x_{\mp i}$ when $x=x_{\pm i}$.

\emph{The identification.} Send the basis element $x_{\sigma i}\wedge x_{\rho j}$ of $\solie_{2m}(K)$ (setting (D), $G=J$) to the matrix $x_{\sigma i}\wedge x_{\rho j}$ of $\altlie_n(K)$ ($G=I_n$). The images are linearly independent, and by \eqref{eq:chain} the map preserves $t$, because the values of $\omega$ on the first basis equal the values of $b$ on the second. We use the notation $v_\alpha$, $h_i$, $W_0'=\langle h_1,\dots,h_m\rangle$ of setting (D) inside $\Lambda^2H'$.

\emph{Lower bound.} For $u\in K^n$ and $X,Y\in\altlie_n(K)$,
\begin{equation}\label{eq:cutform}
t(u\wedge o,X,Y)=o^{\T}XYu+u^{\T}XYo=b(Xo,Yu)+b(Yo,Xu).
\end{equation}
Let $L_o$ be the space of $X\in\altlie_n(K)$ with $Xo\in Ko$. If $Xo=\lambda o$ and $Yo=\lambda'o$ then \eqref{eq:cutform} equals $\lambda\lambda'\ell(u)+\lambda'\lambda\ell(u)=0$. Now $(u\wedge o)o=nu+\ell(u)o=\ell(u)o$, so $\Cut\subseteq L_o$, and $(x\wedge y)o=0$ for $x,y\in H'$, so $\Lambda^2H'\subseteq L_o$. Hence $t$ vanishes on every triple from $L_o$ with an element of $\Cut$, and $A+\Cut$ is null for every null $A\subseteq\Lambda^2H'$. The map $u\mapsto u\wedge o$ has kernel $Ko$, so $\dim\Cut=n-1$. The matrices in $\Lambda^2H'$ have zero last row, and $u\wedge o$, with entries $u_i+u_j$, has zero last row only if $u\in Ko$; so $\Lambda^2H'\cap\Cut=0$. This proves $\nu(\altlie_{2k}(K),t)\ge\nu(\solie_{2k-2}(K),t)+2k-1$ and the last sentence of the proposition.

\emph{The group.} Work over $\Kb$. Let $T$ be the torus of the maps $\tau_s$ with $\tau_sx_{\pm i}=s_i^{\pm1}x_{\pm i}$, $\tau_so=o$, $\tau_se=e$. For $w$ in the span $H'_{\Kb}$ of $H'$ and $\theta\in\Kb$ let $g_{w,\theta}$ be the linear map with
\[
g_{w,\theta}(h)=h+b(h,w)\,o\quad(h\in H'_{\Kb}),\qquad g_{w,\theta}(o)=o,\qquad g_{w,\theta}(e)=e+w+\theta o .
\]
By \eqref{eq:gram} and $b(w,w)=\ell(w)^2=0$, the maps $\tau_s$ and $g_{w,\theta}$ preserve $b$ (for example $b(gh,ge)=b(h,w)+b(h,w)b(o,e)=0$ and $b(ge,ge)=b(e,e)+b(w,w)=1$). Moreover $g_{w,\theta}g_{w',\theta'}=g_{w+w',\theta+\theta'+b(w,w')}$ and $\tau_sg_{w,\theta}\tau_s^{-1}=g_{\tau_sw,\theta}$. So the maps $g_{w,\theta}$ form an abelian group $R$, isomorphic as a variety to an affine space and normalized by $T$, and the semidirect product $G=T\ltimes R$ is a connected solvable linear algebraic group that acts on $\Kb^n$ and preserves $b$. By Lemma~\ref{lem:chain} it acts on $\altlie_n(\Kb)$ by $X\mapsto gXg^{-1}$, with $g(x\wedge y)g^{-1}=gx\wedge gy$, and preserves $t$.

\emph{Weights.} The weight spaces of $T$ on $\altlie_n(\Kb)$ are: the lines $\Kb v_\alpha$, $\alpha\in D_m$; for each $\sigma e_i$ the plane $W_{\sigma e_i}=\langle x\wedge o,x\wedge e\rangle$ with $x=x_{\sigma i}$; and, for the weight $0$, $W_0=W_0'\oplus\Kb y$ with $y=o\wedge e$. By Lemma~\ref{lem:borel} there is a $G$-stable null subspace $V$ of dimension $\nu(\altlie_n(\Kb),t)$, and
\[
V=\langle v_\alpha:\alpha\in S\rangle\oplus\bigoplus_{\sigma,i}V_{\sigma e_i}\oplus V_0,\qquad V_{\sigma e_i}=V\cap W_{\sigma e_i},\quad V_0=V\cap W_0 .
\]

\emph{Two consequences of $R$-stability.} (U) The maps $g_{0,\theta}$ commute with $T$, so they preserve $V_{\sigma e_i}$. Since $g_{0,\theta}$ fixes $x\wedge o$ and sends $x\wedge e$ to $x\wedge e+\theta\,x\wedge o$, a vector of $V_{\sigma e_i}$ outside $\Kb\,x\wedge o$ forces $x\wedge o\in V$; so $V_{\sigma e_i}$ is $0$, $\Kb\,x\wedge o$ or $W_{\sigma e_i}$. (R) Suppose $V_{\lambda}=W_{\lambda}$ for $\lambda=\sigma e_i$, and let $x=x_{\sigma i}$. For $w_0\in\mathcal B'=\{x_{\pm1},\dots,x_{\pm m}\}$ and $\theta\in\Kb$,
\[
g_{\theta w_0,0}(x\wedge e)=x\wedge e+\theta\bigl(x\wedge w_0+b(x,w_0)\,y\bigr)+\theta^2b(x,w_0)\,o\wedge w_0\in V ,
\]
and $\Kb$ is infinite, so the coefficients of $\theta$ and $\theta^2$ lie in $V$. With $w_0\ne x,x^*$ this gives $x\wedge w_0\in V$: every root $\lambda\pm e_j$, $j\ne i$, is in $S$. With $w_0=x^*$ it gives $h_i+y\in V$ and $x^*\wedge o\in V$.

\emph{Four values of $t$}, each from \eqref{eq:chain} and \eqref{eq:gram}; here $x,x'\in\mathcal B'$ have different indices, and we list the choices $(a_r,c_r)$ with a nonzero term.
\begin{enumerate}[(T1)]
\item $t(x\wedge e,x^*\wedge e,h_l)=[x\in\{x_{\pm l}\}]$, from $(x,e),(e,x^*),(x,x^*)$; and $t(x\wedge e,x^*\wedge e,y)=0$, the two terms $(e,x),(x^*,e),(o,e)$ and $(e,x),(x^*,e),(e,o)$ canceling.
\item $t(x\wedge x',x^*\wedge o,x'^*\wedge e)=1$, from $(x',x),(x^*,o),(e,x'^*)$.
\item $t(x\wedge e,x^*\wedge o,h_l)=[x\in\{x_{\pm l}\}]$, from $(x,e),(o,x^*),(x,x^*)$; and $t(x\wedge e,x^*\wedge o,y)=1$, from $(e,x),(x^*,o),(e,o)$.
\item $t(v_\alpha,v_{-\alpha},y)=0$: after $(a_1,c_1)$ and $(a_2,c_2)$ the entry $c_2\in\mathcal B'$ would have to pair with $o$ or $e$.
\end{enumerate}

\emph{The count.} Let $\pi\colon W_0\to W_0'$ be the projection with kernel $\Kb y$ and $A_V=\langle v_\alpha:\alpha\in S\rangle\oplus\pi(V_0)\subseteq\Lambda^2H'_{\Kb}$. Then $A_V$ is null: $S$ is sum-free because $V$ is null, and for $\pm\alpha\in S$ and $z\in V_0$, $\lambda_\alpha(\pi(z))=t(v_\alpha,v_{-\alpha},\pi(z))=t(v_\alpha,v_{-\alpha},z)=0$ by (T4); apply Corollary~\ref{cor:crit}. So $|S|+\dim\pi(V_0)\le\nu(\solie_{2m}(\Kb),t)=\nu(\solie_{2m}(K),t)$, the last equality by Theorem~\ref{thm:main}(c).

\emph{Case I: no $V_{\sigma e_i}$ equals $W_{\sigma e_i}$.} By (U) the $2m$ spaces $V_{\sigma e_i}$ have dimension at most $1$, and $\dim V_0\le\dim\pi(V_0)+1$, so $\dim V\le\nu(\solie_{2m}(K),t)+2m+1$.

\emph{Case II: $V_\lambda=W_\lambda$ for some $\lambda=\sigma e_i$.} Let $x=x_{\sigma i}$. By (R), $h_i+y\in V$ and $x^*\wedge o\in V$. If $V_{-\lambda}=W_{-\lambda}$, then $x\wedge e,x^*\wedge e,h_i+y\in V$ with $t(x\wedge e,x^*\wedge e,h_i+y)=1$ by (T1), contradicting nullity. If $V_\mu=W_\mu$ for $\mu=\rho e_j$, $j\ne i$, put $x'=x_{-\rho j}$; then $x\wedge x'\in V$ by (R), $x^*\wedge o\in V$ and $x'^*\wedge e\in V_\mu$, contradicting (T2). So $V_\lambda$ is the only one of the $2m$ spaces of dimension $2$, and their dimensions sum to at most $2m+1$. By (T3), $t(x\wedge e,x^*\wedge o,z)=z_i+\eta$ for $z=\sum_lz_lh_l+\eta y$, so $z_i+\eta=0$ on $V_0$ and $\pi$ is injective on $V_0$. Again $\dim V\le\nu(\solie_{2m}(K),t)+2m+1$.

In both cases $\nu(\altlie_{2k}(K),t)\le\nu(\altlie_{2k}(\Kb),t)\le\nu(\solie_{2k-2}(K),t)+2k-1$.

\end{document}